\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{16 December 2026}
\begin{document}
\emergencystretch=3em
\title[Step directions in optimal chains]{Step directions in optimal chains\\ of odd regular polygons}
\begin{abstract}
For odd $k\ge1025$ we show that the steps of every
maximum hull animal, read in the positive direction,
stay within $24\pi/k$ of a rotated regular list.
In units of $\pi/k$ the directions are integers.
No later entry lies more than one below any earlier
entry. Thus between records the list can only alternate
between the current record and its predecessor.
The first estimate uses a signed area optimization in
which the path is partitioned into groups. The second
uses translations of a suffix of the actual animal.
Together they give an exact search polynomial in the
number of cells for each fixed side count in this range.
\end{abstract}
\maketitle

\section{Statement}
We maximize the convex hull area of $n$ congruent regular
$k$-gons with disjoint interiors and connected graph of
shared whole sides \cite[II.9]{K}. Put $N=n-1$, $t=\pi/k$
and take apothem $1/2$. Assume $n\ge17$ and odd $k\ge1025$.
By \cite{Side} the centres of a maximizer form a path and
the segment between its ends is a side of their hull.
Take the traversal for which this side closes the path
counterclockwise. Write $P_0,\dots,P_N$ for the centres,
with steps numbered from zero. Rotate so that the first
step has angle zero.

\begin{theorem}\label{main}
The step angles have lifts $h_i t$, with $h_0=0$,
$h_i\in i+2\mathbb Z$, for which there exists a real
$\phi$ satisfying
\[
   |h_i t-\phi-i\pi/n|\le24t\quad(0\le i<N),
       \qquad h_i\le h_j+1\quad(0\le i<j<N).
\]
\end{theorem}
Here a lift is a choice of real angle modulo $2\pi$.
There is no restriction on $n$ relative to $k$. In
particular the estimates apply between the exact regimes
in \cite{Linear,Large}. The proof uses the long-side
result of \cite{Side} for the true maximizer only.

\section{A relaxation by groups}
Let $z_i$ be unit complex vectors for the steps on their
alternating grids, with no anchor, and add a free unit
vector $z_N$. Partition the physical steps into consecutive
nonempty groups, retaining the last vector as a separate
singleton. Let $H$ be the sum of $\det(z_i,z_j)$ over
$i<j$ in different groups. Set $H_*$ to be the maximum
over both vectors and partitions. Write
$F_n=(n/2)\cot(\pi/(2n))$. Singletons and independent
nearest grid rounding give $H_*\ge F_n-n^2t^2$ by
\cite[Section 2]{Linear}. We first study all lists with
\begin{equation}\label{near}
                  H\ge H_*-1.75nt^2 .
\end{equation}

\begin{lemma}\label{size}
Each nonsingleton group has size $m<6nt$.
\end{lemma}
\begin{proof}
Only the external terms involving this group matter.
Each of its vectors is paired by scalar product with
the same vector of length at most $n$, of direction
$\psi$ chosen arbitrarily if zero. Replace the group by
singletons at grid roundings of the angles
\[
              \psi+(j-(m-1)/2)/n,\qquad 0\le j<m .
\]
Round independently to the two bracketing points, with
probabilities preserving the mean angle. Each error has
variance at most $t^2$ since the spacing is $2t$.
The expected external loss is at most
\[
                m(m^2-1)/(24n)+mnt^2/2
\]
by $1-\cos x\le x^2/2$. The new internal pairs give at
least $0.84m(m^2-1)/(6n)-m(m-1)t^2/2$ in expectation.
Indeed $\sin x\ge0.84x$ for $0\le x\le1$, the errors
of a difference have variance at most $2t^2$, and the
second derivative of sine has magnitude at most one.
Thus the expected gain is at least
\[
                 0.098m(m^2-1)/n-mnt^2 .
\]
If $m\ge6nt$ then $m^2-1\ge27n^2t^2$ since $m\ge2$.
This contradicts \eqref{near}.
\end{proof}

\begin{lemma}\label{regular}
For a list satisfying \eqref{near}, the $z_i$ are within
angular distance $24t$ of $e^{\mathrm i(\phi+i\pi/n)}$
for some common $\phi$.
\end{lemma}
\begin{proof}
Replace each group by copies of its complex average, giving
a vector $y$. Let $B$ be the Hermitian matrix with entries
$-\mathrm i$ above the diagonal, $\mathrm i$ below and
zero on it. The external sums are unchanged and the internal
ones vanish, so $2H=y^*By$. As in \cite{Linear} the top
eigenvalue is $S=\cot(\pi/(2n))\ge0.63n$, with eigenvector
$w_i=e^{\mathrm i i\pi/n}$ and gap $D\ge2S/3$.
Writing $b$ for squared distance from $y$ to $\mathbb C w$,
\[
 S\|z-y\|^2+D b\le 2(F_n-H)\le2.21n^2t^2 ,
\]
since $\|z-y\|^2=n-\|y\|^2$. For a unit scalar $\lambda$
chosen by projection we have
$\|y-\lambda w\|^2\le2b+\|z-y\|^2$ by expanding the
square. Hence
\[
             \|z-\lambda w\|\le
  \left(\sqrt{2.21/0.63}+\sqrt{4.42/0.42+2.21/0.63}\right)
      \sqrt n\,t<6\sqrt n\,t .
\]

Holding the other steps fixed, the varying part of $H$
is the scalar product with the $i$-th entry of $Bz$ after
omitting same-group terms. This vector differs from
$S\lambda w_i$ by at most $6nt+6nt$ by Cauchy--Schwarz
and Lemma~\ref{size}. Its length is at least $0.59n$ and
its angular error is at most $\arcsin(12t/0.63)<20t$.
An available grid point costs at most $nt^2/2$ from the
continuous optimum. By \eqref{near} the current cost is at
most $2.25nt^2$, forcing angular distance below $3t$
from the optimum since $0.59(1-\cos(3t))>2.25t^2$.
Take $\phi=\arg\lambda$.
\end{proof}

\section{Transferring the estimate to animals}
Put $J$ equal to twice the centre hull area plus its
perimeter. Recall from \cite{Side} that twice the cell hull
area lies between $J+\pi/2$ and $J+\pi/2+\eta$,
$\eta=(1.02n+1.6)t^2$.

An exact maximizer of the relaxation gives an animal.
Indeed every physical subchain of length $l\ge2$ has
displacement at least $l(2/\pi-24t)>\sec t$, by summing
the regular progression and bounding errors. Consecutive
cells fit by parity. The same argument works for errors
up to $26t$, as needed later.

In this relaxed maximizer each physical vector is within
$t$ of its external vector's direction by exact individual
maximization. Thus each group displacement has length at
least its size times $\cos t$. Adjacent physical group
displacements have nonnegative determinant since merging
them cannot improve $H$. Their directions increase weakly
on a common lift. To see this, a group direction is within
$0.12$ radians of the middle ideal angle of the group by
Lemmas~\ref{size} and \ref{regular}, since its internal
ideal span is below $6\pi t$. Two consecutive such middle
angles differ by at most $\pi/n+6\pi t$. The determinant
sign therefore determines their order. The total physical
displacement is within angular distance
$\arcsin(24t/(2/\pi))<0.12$ of the middle ideal angle
of the entire path. Thus the two closing turns lie
strictly between zero and $\pi$ and the direction makes
one circuit. The group polygon closed by its chord is
convex, allowing collinear subdivisions. Its doubled area
plus perimeter equals $H$ plus the sum of physical group
lengths, since the free vector realizes the closing length.
By inclusion and perimeter monotonicity we obtain
\[
                         J\ge H_*+N\cos t .
\]

Conversely take an actual maximizing animal. By \cite{Side}
the path runs from one end of a hull side to the other.
The opposite boundary visits its extreme centres in path
order by planar separation. Group the steps between those
successive extremes and add a free vector realizing the
closing length. Thus $J\le H+N$. The two comparisons give
\[
              H\ge H_*-\eta-N(1-\cos t)\ge H_*-1.75nt^2.
\]
Lemma~\ref{regular} proves the first assertion after
normalization. A change of one physical step by $\pm2t$,
translating the rest of the path, preserves admissibility
by the $26t$ separation estimate. It is harmless to let
the initial direction vary on its even grid.

\section{The order of cell contacts}
Take the extreme vertices of the full cell hull in positive
order. Each belongs to a unique cell. Nonconsecutive cells
are separated, and a shared side endpoint cannot be extreme
because the two interior angles sum to more than $\pi$.
Call an edge between vertices of distinct cells a bridge.

\begin{lemma}\label{order}
There is one backward bridge, from cell $N$ to cell zero.
Every other bridge goes to a larger index.
\end{lemma}
\begin{proof}
For $i<j$ write $q=P_j-P_i$, $l=j-i$. The direction of
$q$ is within $0.12$ of the middle ideal angle on this
subchain. The following argument uses determinants to
exclude a bridge going from $j$ to $i$.

If $i>0$ and $j\ge n/2$, then
\[
             \det(q,P_0-P_i)>0.12\,l i .
\]
For the ideal list the determinant divided by $li$ is
at least $(2/\pi)^2\sin(j\pi/(2n))$ by geometric summation.
The change is at most $48t$ by the pairwise determinant
expansion. If $j<N$ and $N-i\ge n/2$ the same reasoning
gives $\det(q,P_N-P_j)>0.12\,l(N-j)$, using the ideal
angle difference $(N-i)\pi/(2n)$. These cases cover every
pair except $0,N$.

At a backward bridge the outward unit normal must be
within $0.01$ in Euclidean distance of the left normal
of $q$. Indeed the two contact radii lie within angle
$t$ of the outward normal and differ by at most
$\sec t\sin t$, whereas $|q|\ge1$. The preceding determinant
bounds therefore put some centre ahead of an incident centre
by more than $0.10$ in outward projection. This is impossible
since centred supports range from $1/2$ to $\sec t/2$.
Some backward bridge is necessary by cyclic order and the
hull contains more than one cell among its extreme vertices.
After the transition from $N$ to zero there cannot be
another such transition without revisiting an extreme
arc of an end cell. More explicitly, its normal must
be the unique zero near the left normal of $P_N-P_0$
of the translated support difference. The derivative of
the centre term there has magnitude at least
$0.99|P_N-P_0|$, and the two centred support derivatives
together have magnitude at most $\tan t$ almost everywhere.
This proves uniqueness.
\end{proof}

\section{A monotone sequence of directions}
Write $b$ for the midpoint of the backward bridge.
For each cut between cells $i$ and $i+1$ there is one
forward bridge crossing the cut, with midpoint $c_i$.
By convexity the rays from $b$ through $c_i$ turn
counterclockwise through less than $\pi$ in total.
They are distinct for distinct bridges since $b$ is in the
relative interior of a side and each ray into the interior
has just one further boundary intersection. Let $\alpha_i$
be the angle of $c_i-b$ plus $\pi/2$, lifted in this order.

\begin{lemma}\label{nearest}
The physical angle $h_i t$ is a nearest allowed angle to
$\alpha_i$ modulo $2\pi$.
\end{lemma}
\begin{proof}
Translate the suffix of cells with indices above $i$ by
a vector $v$. Twice the area of the resulting convex hull
is convex as a function of the translation parameter along
this line. Indeed on every line parallel to $v$ the extreme
longitudinal coordinates are a maximum and a minimum of
affine functions, by taking convex combinations of vertices
with the transverse coordinate fixed. Integrate their
difference over the unchanged projection.

For small translations the old extreme vertices in the
same order still give a convex polygon contained in the
new hull. The shoelace sum on them changes by
$2\det(v,b-c_i)$, since the suffix vertices are consecutive
and their internal terms telescope. Thus this linear
change is a global lower bound on the change of doubled
area by convexity along the line. Its coefficient vector
has angle $\alpha_i$. The changes to either neighbouring
grid point are feasible. Neither can improve this linear
form, so the chosen direction is nearest on its grid.
\end{proof}

Choose a common multiple of $2\pi$ to add to the $\alpha_i$.
We may then suppose $|h_i t-\alpha_i|\le t$ for all $i$.
Indeed the two spans are less than $\pi+48t$ and $\pi$,
respectively. To exclude a wrap, observe also that an
earlier step exceeds any later step by at most $48t$ by
regularity. A jump of the lift difference by $2\pi$ in
either direction would require a forward step difference
at least $2\pi-2t$ or a backward one at least $\pi-2t$.
This gives $h_i-h_j\le2$ for $i<j$.

\section{Excluding a drop of two}
Equality would require $\alpha_i=\alpha_j=\alpha$,
$h_i t=\alpha+t$ and $h_j t=\alpha-t$. Consider the entire
group of cuts sharing this forward bridge, from cell $a$
to cell $b'$ say. The steps numbered $a$ through $b'-1$
have directions $\alpha$ on one parity and $\alpha\pm t$
on the other. Both signs occur. Permute the latter to put
all minus signs first. The group displacement is unchanged.
The modified path is admissible since individual directions
change by at most $2t$ and the separation estimate used
only the uniform bound. All old extreme cell vertices
are retained by Lemma~\ref{order}, as the intermediate
cells contributed none.

Write $\beta$ for the directed bridge angle. It is within
$0.02$ of $\alpha$ modulo $2\pi$, by the group directions
and the radius difference bound of Lemma~\ref{order}.
If $\beta\ge\alpha$ on this lift, the prefix through the
first minus step projects on the outward bridge normal
by at least $\sin t$, since it has at most one preceding
step at $\alpha$. If $\beta\le\alpha$, the suffix from
the last plus step has outward projection at most
$-\sin t$, so its starting centre is ahead of the final
centre by at least $\sin t$. Either way a retained support
line is exceeded by an intermediate cell since
$\sin t>(\sec t-1)/2$. This strictly increases the area,
a contradiction. Theorem~\ref{main} follows.

\section{A finite search}
After each strict record $h$ and before the next one,
the only possible values are $h$ and $h-1$. Parity
forces alternation, starting at $h$. Since $|\phi|\le24t$,
all records after zero are in $\{1,\ldots,k+48\}$.
Consequently it suffices to choose $r$ of these integers
in increasing order and a composition of $N$ into $r+1$
positive lengths, for $0\le r\le\min(N-1,k+48)$.
The number of words tested is at most
\[
    \sum_r\binom{k+48}{r}\binom{N-1}{r}
                      =\binom{N+k+47}{k+48}.
\]
Discard words failing the common phase test, by intersecting
the intervals for $\phi$. Each remaining word is feasible
by separation. Compute its hull area and retain all words
with maximum value, identifying reversal and reflection
if desired. For fixed $k$ this uses polynomially many bit
operations in $n$. Coordinates lie in a fixed real
cyclotomic extension with coefficients of bit size
$O_k(\log n)$ in a fixed basis. Orientation and area
comparisons have the same bit bound on their operands
by summing at most $nk$ terms of bounded algebraic degree.
One may determine signs by rational isolation in the fixed
field, since a nonzero norm after clearing fixed denominators
is an integer and the remaining conjugates grow polynomially.
For $n<17$ use \cite{Linear}. The search can still be large
and gives no polynomial bound in both parameters together.

The file \texttt{Item21Steering.lean} checks the group
opening budget, spectral inequalities and scalar direction
and record implications. The geometric and optimization
arguments remain written proofs.

\end{document}